\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,pict2e}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Two divisors of cubic polynomial values and the largest prime factor},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}

\newcommand{\cR}{\mathcal R}

\newcommand{\e}{\mathrm e}
\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Nm}{N}
\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Two divisors of cubic polynomial values\\[3pt]
and the largest prime factor\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $F\in\Z[T]$ be any cubic irreducible over $\Q$. We prove that
the lower limit of the proportion of integers $X<n\le 2X$ for which
$|F(n)|$ has a prime factor exceeding $n^{1+1/5000}$ is at least
$1/(1\,859\,256)$. Both constants are independent of $F$.
The main estimate counts divisors $md$ of $F(n)$ with independent
weights on the two roots modulo $m$ and $d$. For each fixed
$0<u<1/93$ it gives an error $O(X^{1-\delta})$ for some $\delta>0$
and a range of factor sizes with $md\asymp X^{1+u}$.
We represent a prescribed root by an element of norm a bounded
multiple of $m$. After a differencing step of Hu we keep the
resulting arithmetic progressions. This reduces the problem to
the additive energy of reciprocals in a translated progression.
A weighted count of pairs and triples of distinct primes then
measures the excess of the logarithm of the small prime part
over its mean.
\end{abstract}

\section{Two divisors beyond the length of the interval}\label{sec:results}

Let $P^+(m)$ denote the largest prime divisor of a positive integer $m$,
with $P^+(1)=1$. Throughout the paper $F\in\Z[T]$ has degree three
and is irreducible over $\Q$. Consider the question of finding a large
prime factor of $|F(n)|$ on a positive proportion of the integers
$n\in(X,2X]$. Can both the exponent and the proportion be made
explicit for all such $F$?

\begin{thm}\label{th:large}
For $0\le c<149/744000$,
\begin{equation}\label{eq:density}
 \liminf_{X\to\infty}\frac1X
 \#\{X<n\le2X:P^+(|F(n)|)>n^{1+c}\}
 \ \ge\ \frac{149/372000-2c}{1-2c}.
\end{equation}
In particular the right hand side is $1/(1\,859\,256)$ at $c=1/5000$.
\end{thm}

The polynomial is fixed in taking the limit. The threshold in $X$
may depend on it. No restriction is placed on its leading coefficient,
discriminant, Galois group or fixed prime divisors.

For $T^3+2$, Hooley \cite{Hoo78} obtained a lower bound for
$\max_{n\le X} P^+(n^3+2)$ with exponent $1+1/30$ under his
$R^*$ hypothesis on short sums. Heath-Brown
\cite[Introduction and Theorem~1]{HB} describes this conditional
result and proves unconditionally that the exponent $1+10^{-303}$
works for a positive proportion in $(X,2X]$. Irving
\cite[Theorem~1.1]{Irving} raised it to $1+10^{-52}$.
These last two results compare the prime to a power of $X$.
Ermoshin \cite[Theorem, p.~3]{Erm} proved the existence of
a positive gain for every monic irreducible cubic. The dependence
of the gain on the polynomial is discussed in the introduction
of that paper. In degree four, Dartyge and Maynard
\cite[Theorem~1.1]{DM} treated monic irreducible quartics
with cyclic or dihedral Galois group.

Two recent preprints apply to all irreducible cubics. Entin and
ChatGPT 6.3 Astra \cite[Theorem~3 and Corollary~1]{EA} obtain
any fixed proportion $\varrho<2/3$ with a gain depending on $F$
and $\varrho$. That corollary is unconditional. In their
notation they take $c=2^{-240}/10^6$ in the proof of Theorem~3
in \S8 and $\delta<c/2$ in the proof of the corollary in \S2. Hu \cite[Theorem~1.1]{Hu}
obtains a positive gain and proportion depending on the polynomial
in every degree at least three. In Theorem~\ref{th:large} the
point is to give a numerical exponent and proportion together
throughout degree three. Its proof uses two ideas of Hu described
below. We give all the arguments for the exponential sums here.

\subsect{How two small primes can detect a large one}
Measure the size of a prime $p$ by $t=\log p/\log X$.
The sum of these sizes over the prime factors of $|F(n)|$,
with multiplicity, is $3+o(1)$. Those below a sufficiently large
constant times $X$ account on average for $1+o(1)$. If they
contribute less than $1-2c$ by a fixed amount, the remaining
mass, carried by at most two primes, forces a prime larger
than $n^{1+c}$. The idea of proving an excess on the other side
of the mean goes back to Heath-Brown \cite[\S2]{HB}.

For example, consider one prime of size $r$ close to $.77$.
The expected contribution from other primes of size $s<1-r$
can be calculated by counting residue classes up to moduli just
below $X$. It accounts for $1-r$ per occurrence of the first
prime in a logarithmically weighted average. There is still a
short interval of interest above $1-r$. At $r=.77$, the point
$s=.235$ gives $r+s=1.005$, and we can count this pair with
the same density as below the line $r+s=1$. The extra contribution
forces a positive mean excess. To obtain \eqref{eq:density} we
will also split the first size into two, for example $.32+.45$
or $.62+.15$. Different choices may occur at the same $n$.
Section~\ref{sec:mass} bounds their combined weight by the excess.

\begin{center}
\begin{minipage}{.93\linewidth}
\tableofcontents
\end{minipage}
\end{center}

\subsection{The estimates on roots}

The distribution of roots over all integer moduli was studied
by Hooley \cite{Hoo64}. For a general approach through the
Chinese remainder theorem see Kowalski and Soundararajan
\cite[Theorem~1.2 and \S2.2]{KS}. We will estimate a sum
over two factors of prescribed sizes, with a weight on each
of the two corresponding roots.

Write $m\sim M$ for $M<m\le2M$ and put
\[
  \cR(m)=\{z\bmod m:F(z)\equiv0\pmod m\},\qquad \rho(m)=|\cR(m)|.
\]
For $z\in\cR(md)$ write $z_m,z_d$ for its reductions. The full
root modulo $md$ is always counted, even when $(m,d)>1$.
Set $\e(t)=\exp(2\pi i t)$ and $\e_q(t)=\e(t/q)$.
We first state the estimate for arguments $n$ in a real interval.

\begin{thm}\label{th:count}
Let $H=M^{1/3}\ge 2$, $H^{3/4}\le P\le H$, $K=MP$ and
\begin{equation}\label{eq:cost}
 \cB=\sqrt{P/H}+(H^3/P^4)^{1/16}.
\end{equation}
Let $X\ge H$. For complex numbers $\beta(d,y)$, $d\sim P$,
$y\in\cR(d)$, with $|\beta(d,y)|\le 1$, set
\[
 \Delta(m,x;I,J)=\sum_{\substack{d\sim P\\d\in J}}
 \ \sum_{\substack{z\in\cR(md)\\z_m=x}}\beta(d,z_d)
 \left(\sum_{\substack{n\in I\cap\Z\\ n\equiv z\bmod md}}1
               -\frac{|I|}{md}\right).
\]
Here $I,J$ are half-open intervals open on the left and $|I|$
denotes real length. For every $\eps>0$,
\begin{equation}\label{eq:count}
 \sum_{m\sim M}\ \sum_{x\in\cR(m)}
 \sup_{\substack{I\subset[X,2X]\\ J\subset(P,2P]}}
 |\Delta(m,x;I,J)|
 \ll_{\eps,F}
 H^\eps\left(K\cB+(K\cB)^{2/3} X^{1/3}\right).
\end{equation}
The same bound holds on interchanging the roles of the rows and
columns, with $H,K,\cB$ defined as above.
\end{thm}

Thus one can use independent complex coefficients on the two
roots and vary the intervals with one of them. A bound by fixed
powers of the divisor function costs only a change in $\eps$.
For $(r,s)=(\log M,\log P)/\log X$ let $u=r+s-1$.
The condition $K\cB<X^{1-\delta}$ for some fixed $\delta>0$
at a fixed point with $u>0$ is, for large $X$,
\begin{equation}\label{eq:domain}
 0<u<\min\left(\frac{r/3-s}{2},\frac{4s-r}{16}\right).
\end{equation}
We denote this open triangle by $\cD$. Equivalently,
\begin{equation}\label{eq:triangle}
 0<u<1/93,\qquad \frac{1+17u}{5}<s<\frac{1-5u}{4}.
\end{equation}
On compact subsets of $\cD$ there is a uniform power saving over
$X$ in \eqref{eq:count}. At the upper vertex the exponents are
$(r,s)=(24/31,22/93)$, and $P=H^{11/12}$ balances the two terms
of \eqref{eq:cost}. We do not obtain a saving at that vertex.

\begin{thm}\label{th:exp}
With $M,P,H,K$ as in Theorem~\ref{th:count}, for $1\le |h|\le K$,
$h\in\Z$, and complex weights bounded by one,
\begin{equation}\label{eq:exp}
 \left|\sum_{m\sim M}\sum_{d\sim P}
 \sum_{z\in\cR(md)}\alpha(m,z_m)\beta(d,z_d)\e_{md}(hz)\right|
 \ll_{\eps,F} H^\eps K\cB.
\end{equation}
\end{thm}

\subsection{From a prescribed root to a short sum}

The problem of parametrizing roots of polynomial congruences by
ideals, including ideals in nonmaximal orders, has been studied
by Welsh \cite[Theorems~2 and~4]{Welsh}. Our purpose is to keep
an arbitrary coefficient on each given root. For a root $x$
modulo $m$ we choose one small element of the corresponding
congruence lattice. Its norm is $gm$ with $g$ a bounded nonzero
integer. Entin and ChatGPT 6.3 Astra \cite[\S4.1, (4.1)]{EA}
use the same bounded multiple for prime moduli. Here we retain
the chosen root even if several roots give the same element.

In a cubic field this gives three coordinates $t,u,v$ of size
$O_F(H)$. For fixed $u,v$ an identity of Hu
\cite[Lemma~3.1, (3.4)]{Hu} reduces the main phase to a single
reciprocal in $t$, modulo a divisor $q$ of an index form of
size $O_F(H^3)$. In the simplest case the sum takes the form
\[
       \sum_{p\sim P}\sum_{t\in I} w(t)b_p(t)
             \e_q\left(\frac{a_1}{p(t-s_0)}\right),
       \qquad |I|\ll H,
\]
where $b_p$ is periodic modulo $p$ and $p$ is an integer.
Fractions inside modular characters denote multiplication by
a modular inverse whenever this convention is used.
Following Hu \cite[\S6, especially (6.3)]{Hu}, group the $t$'s
by residue class modulo $p$ before applying Cauchy--Schwarz.
Two elements of a class differ by $pj$. In the resulting phase
the factor $p$ cancels. Keeping the common class modulo $|j|$
now gives two progressions with at least $P$ available positions
each, up to constants. The energy of sums of two reciprocals suffices because
$P^4$ can exceed $H^3$. This is where the degree enters.

Sections~\ref{sec:energy} and~\ref{sec:exchange} prove the analytic
estimate for the progressions. Sections~\ref{sec:norm}--\ref{sec:sum}
carry it back to the original roots. They account in particular
for primes dividing more than one of the moduli. Section~\ref{sec:intervals}
passes to intervals. All logarithms are natural. Constants may
depend on $F$, and a factor $H^{o(1)}$ in an upper bound denotes
a cost $O_{\eps,F}(H^\eps)$ for every $\eps>0$.

\par\Needspace{7\baselineskip}
\section{The mass supplied by two and three primes}\label{sec:mass}

In this section we deduce Theorem~\ref{th:large} from
Theorem~\ref{th:count}. We may replace $F$ by $-F$ to make its
leading coefficient $a$ positive. Choose a constant $C_F>1$
large enough that $|F(n)|<(C_F X)^3$ for $X<n\le2X$ and large $X$.
In this section put $Z=C_F X$, $L=\log Z$ and $t(p)=\log p/L$
for a prime $p$. This change from $\log X$ ensures that the total
mass never exceeds three. Let $n$ be uniform on $(X,2X]\cap\Z$.

\subsection{Local densities and their range}

We use the elementary bounds
\begin{equation}\label{eq:local}
       \sup_{k\ge 1}\rho(p^k)\ll_F1,\qquad
                   \rho(m)\ll_{\eps,F} m^\eps .
\end{equation}
Indeed, take $U,V\in\Z[T]$ with $UF+VF'=D$ a nonzero integer.
For $b=v_p(D)$ and $k>2b$, a root modulo $p^k$ has derivative
of valuation at most $b$. For $b=0$ each root modulo $p$ has at
most one lift to every power, by the first-order Taylor formula.
For $b>0$, any two roots agreeing modulo $p^{b+1}$ agree modulo
$p^{k-b}$ by the same formula applied to their difference.
This gives at most $p^{2b+1}$ roots. These primes and the
moduli with $k\le2b$ belong to finite sets.
Multiplicativity proves the second bound.

For the prime average we use
\begin{equation}\label{eq:pit}
           \sum_{p\le z}\rho(p)\log p\sim z.
\end{equation}
In fact $f(T)=a^2F(T/a)$ is monic integral and irreducible.
Let $\xi$ be a root. Outside the primes dividing $a\operatorname{disc}(f)$,
the roots of $F$ correspond to the degree one primes of $\Q(\xi)$
over $p$. This follows by reducing $\Z[\xi]$ modulo $p$, since
the index in the ring of integers is then prime to $p$.
The prime ideal theorem for this fixed field gives \eqref{eq:pit}
by partial summation, since prime ideals of residue degree at least
two contribute $O(\sqrt z\log z)$ up to norm $z$.
For the prime ideal theorem see Lagarias and Odlyzko \cite{LO}
in the form of Hulse and Murty \cite[Theorem~1.1]{HM}.
In particular the finite measures
\begin{equation}\label{eq:weak}
      \sum_{p\le Z}\frac{\rho(p)}{p}t(p)\,\delta_{t(p)}
           \quad\text{converge weakly to}\quad \dd t \quad\text{on }[0,1],
\end{equation}
by summation by parts.

For the mass of small prime factors counted with multiplicity,
\[
           Y=\sum_{p\le Z} t(p)v_p(|F(n)|),
\]
we have
\begin{equation}\label{eq:mean}
       0\le Y\le 3,\qquad \E Y=1+o(1).
\end{equation}
For $p\le Z$ the first powers give the total mass in \eqref{eq:weak}
up to $O_F(1/L)$, since counting in a residue class incurs an error
$O(1)$ and $\pi(Z)\ll_F X/L$. For $p^j\le Z$ with $j\ge2$,
\eqref{eq:local} and $\sum_p(\log p)/p^2<\infty$ give $O_F(1/L)$
for the main terms and $O_F(X^{-1/2}\log X)$ for the rounding errors.
For each $p\le Z$ the first power of $p$ exceeding $Z$ divides
$F(n)$ for $O_F(1)$ integers in the interval by \eqref{eq:local}.
These events together have probability $O_F(1/L)$ and $Y$ is bounded.

Write $(t_i)$ for the list of masses of the \emph{distinct} primes
$p_i\le Z$ dividing $F(n)$. For $k\ge1$ put
\[
 \nu_k(G)=\E\sum_{i_1,\ldots,i_k}^{*}
      t_{i_1}\cdots t_{i_k}G(t_{i_1},\ldots,t_{i_k}),
\]
where the star denotes ordered selections without repetition.
We need the measure on two regions. The first is the usual
restricted range for correlations of prime factors. Compare
Bharadwaj and Rodgers \cite[Proposition~3 and Lemma~8]{BR},
who divide by the logarithm of the sampled integer. The
restriction to a total below $1/3$ in their normalization
becomes a total below one here. The second region extends
across this boundary.

\begin{lem}\label{lem:lists}
For fixed $k$ and bounded Riemann integrable $G$ on $[0,1]^k$
supported on $\sum t_i\le 1-\delta$ with fixed $\delta>0$,
we have $\nu_k(G)\to\int G$.
For $k\ge2$ the same conclusion holds for continuous $G$
compactly supported in
\[
       0<t_i<1,\qquad (t_1+\cdots+t_{k-1},t_k)\in\cD.
\]
On either open region, including $\sum t_i<1$ in the first
case, we have $\liminf_{X\to\infty}\nu_k(G)\ge\int G$ for bounded
nonnegative $G$ continuous on an open subset of the region
and zero outside that subset.
\end{lem}

\begin{proof}
In the first region, put $l=p_1\cdots p_k$ for a list of
distinct primes. The count of $n$ is $X\rho(l)/l+O(\rho(l))$.
There are $O_{k,F}(X^{1-\delta})$ possible lists and $\rho(l)\ll_{k,F}1$.
After dividing by the size of the interval the main term is
the product of the measures in \eqref{eq:weak} with repeated
primes removed. The largest atom tends to zero, so this removal
costs $o(1)$. The limiting measure gives no mass to the discontinuity
set of $G$.

For the second assertion, take a box whose closure lies in
the indicated region. Put $m=p_1\cdots p_{k-1}$, $d=p_k$. Use as coefficient
of $m$ the sum of the products of the first $k-1$ masses over
its representations by distinct primes
in the first $k-1$ intervals of the box. It is bounded by $(k-1)!$.
Use $t(p_k)$ on the allowed primes $d$ and zero otherwise.
These coefficients are independent of the roots.
On the $O_k((\log X)^2)$ dyadic rectangles involved,
Theorem~\ref{th:count} gives in total $o(X)$ error, by \eqref{eq:domain}. Indeed
the normalized logarithms of $M,P$ to base $X$ differ from
the corresponding coordinates to base $Z$ by $O_{k,F}(1/\log X)$
on these dyadic ranges. They stay in a compact subset of $\cD$.

We still have to remove the cases $d\mid m$ from this calculation.
Each such list contributes $O_{k,F}(1)$ arguments, since $md>X$,
and its main term $X\rho(md)/(md)$ is also bounded.
As $d>Z^{1/5}$ and $md<Z^{1+1/93}$, only
$O_{k,F}(Z^{1+1/93-1/5})$ such lists occur. Indeed the last
prime must be one of the first $k-1$, whose product is bounded
by that power of $Z$. Their removal therefore costs $o(X)$.
For the remaining lists, the Chinese remainder theorem again
gives the product of \eqref{eq:weak} after removal of coincidences.
This proves convergence on boxes, and
approximation by step functions proves the continuous case.
For the lower bounds, take finitely many disjoint boxes from
the interior and use positivity, then exhaust the region.
\end{proof}

\subsection{Three ways of choosing the first divisor}

We seek a lower bound for $\E(Y-1)_+$, where $w_+=\max(w,0)$.
Reserve the primes of mass at most $1/4$ for the second divisor,
and write
\[
              T=\sum_{t_i>1/4} t_i.
\]
Choose one or two entries of the list and let $r$ be their
total mass. In each row of Table~\ref{tab:choices} require
$3/4<r<4/5$. Let $v$ be the sum of the chosen masses greater
than $1/4$. The weight $w$ already includes the product of
the chosen masses. All terminating decimals denote exact
rational numbers.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Chosen masses & $v$ & $w$\\
\midrule
$r$ alone & $r$ & $8r/(2+r)^2$\\[3pt]
$.25<x<.39<y<.55$, $x+y=r$ & $r$ & $54xy/(2+r)^3$\\[3pt]
$.55<x<.75$, $0<y<.25$, $x+y=r$ & $x$ & $108xy/(5+x)^3$\\
\bottomrule
\end{tabular}
\caption{The mass intervals charged to $T$ are disjoint.
In the last row the smaller prime is already in the first divisor.}
\label{tab:choices}
\end{table}

For each choice the total mass of the remaining entries of size
at most $1/4$ is at most $Y-T-(r-v)$. Subtracting $1-r$ gives
an upper bound $Y-1-(T-v)$ for the difference. We therefore
consider
\begin{equation}\label{eq:mark}
          D(n)=\sum_{\text{choices}} w\,[Y-1-(T-v)] .
\end{equation}
For a lower bound on its expectation, first use the remaining
entries of mass $s<1-r$. In the limiting integral from
Lemma~\ref{lem:lists}, integration over $s$ gives exactly $1-r$.
This cancels the subtraction, for which $r\le4/5$ gives the first
assertion of the lemma. Now take $(r,s)\in\cD$, where
$1-r<s<1/4$. These primes contribute in addition. The last prime
must be distinct from both selected primes in the last two rows,
as required by the lemma. Positivity on the two open regions gives
\begin{equation}\label{eq:integral}
 \liminf_{X\to\infty}\E D(n)\ge
 \iint_{\cD}\left(
   \frac8{(2+r)^2}+\frac{54\ell(r)}{(2+r)^3}
       +\int_{.55}^{.75}\frac{108}{(5+x)^3}\dd x
 \right)\dd r\dd s ,
\end{equation}
where $\ell(r)=\min(.39,r-.39)-.25$.
Indeed, in the second row $x>.25$ forces $r-x<.55$, and $y>.39$
requires $x<r-.39$. In the last row every $.55<x<.75$
gives $0<r-x<.25$. In these rows the substitution
$(x,y)\mapsto(x,r)$ has Jacobian one. The two roles are
distinguished, so no permutations need to be counted.

\subsection{Paying for all choices at once}

The reason for the three weights is the following inequality
for each $n$,
\begin{equation}\label{eq:point}
                  D(n)\le (Y-1)_+.
\end{equation}
It is immediate when $Y\le1$ or there is no choice. Otherwise
$T>.55$. Divide by $Y-1$. Since $T\ge v$ and $Y-1\le 2$,
the normalized factor in brackets in \eqref{eq:mark} is at most
$(2+v-T)_+/2$.

In the first row the contribution per entry is at most $r/T$,
by $4T(2+r-T)_+\le(2+r)^2$. In the second row the inequality
\[
             27 T^2(2+r-T)_+\le4(2+r)^3
\]
follows by applying the arithmetic--geometric mean inequality
to $T/2,T/2,2+r-T$ when the last term is positive.
Thus each pair costs at most $4xy/T^2$. If $B,C$ denote
the masses in the two intervals in this row, we can drop the
condition on $x+y$ and bound the sum by
$4BC/T^2\le(B+C)^2/T^2\le(B+C)/T$.

In the last row, for each fixed entry $x$, the eligible $y$'s
sum to at most $3-T$. We have
\[
             54T(3-T)(2+x-T)_+\le(5+x)^3
\]
by the same inequality on $2T,3-T,2+x-T$ when the last term
is positive. This bounds the contribution per entry $x$ by
$x/T$. The four intervals charged to $T$ are disjoint, so
the bounds sum to at most one. This proves \eqref{eq:point}.

\subsection{The numerical bound}

In coordinates $(r,u)$, with $u=r+s-1$, the two bounds in
\eqref{eq:domain} cut out
\[
        0<u<\min\left(\frac{4r-3}9,\frac{4-5r}{12}\right).
\]
The Jacobian is one. The base has length $1/20$ and the
height is $1/93$, giving area $1/3720$. The $r$-coordinates
of the vertices are $A=3/4$, $B=24/31$, $C=4/5$.
\begin{figure}[htbp]
\centering
\begingroup\small\setlength{\unitlength}{.98pt}
\begin{picture}(386,122)(-40,-22)
  \color{ink!7}\polygon*(0,0)(150,80)(310,0)
  \color{ink!28}\polygon*(186,0)(186,62)(310,0)
  \color{ink!70}\linethickness{.45pt}
  \Line(186,0)(186,62)
  \multiput(150,0)(0,5){16}{\line(0,1){2.4}}
  \multiput(-10,80)(5,0){32}{\line(1,0){2.4}}
  \color{ink}\linethickness{1pt}\polyline(0,0)(150,80)(310,0)
  \color{black}\linethickness{.5pt}
  \put(-10,0){\vector(1,0){344}}
  \put(-10,0){\vector(0,1){96}}
  \put(-1,94){\makebox(0,0){$u$}}
  \put(341,0){\makebox(0,0){$r$}}
  \put(-14,80){\makebox(0,0)[r]{$1/93$}}
  \put(0,-12){\makebox(0,0){$3/4$}}
  \put(150,-12){\makebox(0,0){$24/31$}}
  \put(186,-12){\makebox(0,0){$.78$}}
  \put(310,-12){\makebox(0,0){$4/5$}}
  \put(56,54){\makebox(0,0){$(4r-3)/9$}}
  \put(258,54){\makebox(0,0){$(4-5r)/12$}}
  \put(113,25){\makebox(0,0){$\cD$}}
\end{picture}
\endgroup
\caption{The extra range for the last prime. The darker triangle
is the part where the length $\ell(r)$ has reached $.14$.}
\label{fig:range}
\end{figure}

For normalized area measure the means satisfy
\[
 \bar r=(A+B+C)/3<.775,\qquad
 \overline{\ell(r)}
  =\bar r-.64-\frac{(C-.78)^3}{3(C-A)(C-B)}
  =\frac{20563}{155000}>.132.
\]
Indeed $\ell(r)=r-.64-(r-.78)_+$ and the triangle to the
right of $r=.78$ in Figure~\ref{fig:range} has relative area $(C-.78)^2/((C-A)(C-B))$,
with mean excess $(C-.78)/3$. Also $\ell(r)\ge.11$.
By Jensen's inequality for the first term of \eqref{eq:integral},
the part of the second with length $.11$, and the average in
$x$ in the last term, the mean of the integrand is at least
\[
  \frac8{(2.775)^2}
  +\frac{54\cdot .11}{(2.775)^3}
  +\frac{54\cdot .022}{(2.8)^3}
  +\frac{108\cdot .20}{(5.65)^3}>1.49.
\]
For the residual length $\ell(r)-.11$ we used $r\le.8$.

Combining \eqref{eq:point}, \eqref{eq:integral} and \eqref{eq:mean}
gives
\[
       \liminf_{X\to\infty}\E(1-Y)_+
        =\liminf_{X\to\infty}\E(Y-1)_+\ge\frac{149}{372000}.
\]
There are at most two prime factors above $Z$ with multiplicity.
If $P^+(|F(n)|)\le n^{1+c}$ they contribute at most
$2+2c+O_F(1/L)$ to the total mass $3+O_F(1/L)$.
Then $(1-Y)_+\le 2c+O_F(1/L)$. In all cases $(1-Y)_+\le1$.
Taking expectations proves \eqref{eq:density}. \qed

\par\Needspace{7\baselineskip}
\section{Two reciprocals on a progression}\label{sec:energy}

After differencing we will have to sum over two variables in
the same arithmetic progression. Its step can share primes with
the modulus. We keep track of this dependence because the step
will subsequently be summed.

\begin{lem}\label{lem:energy}
Let $q\ge2$, $B,j\in\Z$, $j\ne0$, and put $g=(q,j)$,
$m=q/(q,j^2)$. Let $N$ be a positive integer with $100N\le m$.
For $1\le x\le N$ write $f_x=B+jx$, keeping only those indices
for which $(f_x,q)=1$. The number $E$ of quadruples of retained
indices with
\[
           f_x^{-1}+f_y^{-1}\equiv f_z^{-1}+f_t^{-1}\pmod q
\]
satisfies
\begin{equation}\label{eq:energy}
         E\ll_\eps q^\eps g^4
              \left(N^2+\frac{N^{7/2}}{\sqrt q}\right).
\end{equation}
\end{lem}

For a prime modulus and unit step one may reduce a nonzero level
of the sum of two reciprocals to a modular hyperbola in a
translated square, as in Cilleruelo and Garaev
\cite[Theorem~1, (4)]{CG}. We use their small-coefficient
argument, which they trace to Heath-Brown \cite{HB78},
dealing separately with levels that become linear.
For comparison, Bourgain and Garaev treat higher moments on
translated intervals in prime fields \cite[Theorem~1]{BGP}
and on initial intervals for general moduli \cite[Theorem~1]{BGR}.

\begin{proof}
Fix a level $\lambda\bmod q$ of $f_x^{-1}+f_y^{-1}$.
Clearing denominators gives
\[
 A_0xy+B_0(x+y)+C_0\equiv0\pmod q,\qquad
 A_0=j^2\lambda,\quad B_0=j(\lambda B-1),\quad C_0=\lambda B^2-2B.
\]
We have $jB_0-BA_0=-j^2$. Thus the $m$ pairs
$(bA_0,bB_0)$ modulo $q$ with $0\le b<m$ are distinct.
Divide the square of side $q$ into
$\lfloor\sqrt{mN}/2\rfloor$ by $\lfloor\sqrt{m/N}/2\rfloor$
equal boxes. Taking a difference in a common box gives $1\le b<m$
and integers $A,C$, not both zero, with
\[
  A\equiv b A_0,\quad C\equiv b B_0\pmod q,\qquad
  |A|\ll q/\sqrt{mN},\qquad |C|\ll q\sqrt{N/m}.
\]
Each pair on the level satisfies an integer equation
\[
                    Axy+C(x+y)+D=0.
\]
Here $D\equiv bC_0\bmod q$ and $|D|\le |A|N^2+2|C|N$,
so there are $O(1+N^{3/2}/\sqrt m)$ possibilities.

If $A\ne0$, factor the equation as
\[
                     (Ax+C)(Ay+C)=C^2-AD.
\]
Every pair on the original level satisfies
$Ax+C\equiv bj f_x/f_y\bmod q$, and likewise with $x,y$
interchanged. Both factors are nonzero since $q\nmid bj^2$.
Hence the right hand side is nonzero if there is a solution.
It is of polynomial size in $q$, so there are $O_\eps(q^\eps)$
pairs for each $D$ by the divisor bound. Counting the first
pair freely, these levels contribute at most
\[
     O_\eps\big(q^\eps N^2(1+gN^{3/2}/\sqrt q)\big)
\]
to $E$, since $(q,j^2)\le g^2$.

If $A=0$, the small coefficient $C$ is nonzero and
\[
         jC\equiv-bj^2\pmod q,\qquad
             r:=q/(q,bj^2)\mid\lambda.
\]
The bound $(q,jC)\le g(q,C)\le g|C|$ gives
\[
             r\gg g^{-1}\sqrt{m/N}
                    \ge g^{-2}\sqrt{q/N}.
\]
For every pair on such a level we have $r\mid 2B+j(x+y)$.
At fixed $r\mid q$ this leaves $O(N+gN^2/r)$ pairs. The union
over the eligible divisors $r$ contains at most
$O_\eps(q^\eps(N+g^3N^{5/2}/\sqrt q))$ pairs.
For each one, its level is determined, and there are at most
$N$ pairs on that level, since the $f_x$ are distinct modulo
$q$ for $N\le q/g$. This proves \eqref{eq:energy}.
\end{proof}

\begin{cor}\label{cor:bil}
Under the hypotheses of Lemma~\ref{lem:energy}, if $(a,q)=1$
and $|\alpha_x|,|\beta_y|\le 1$, then, over the retained indices,
\begin{equation}\label{eq:bil}
 \left|\sum_{x,y}\alpha_x\beta_y
       \e_q\left(\frac{a}{f_x f_y}\right)\right|
 \ll_\eps q^\eps N^2 g
       \left(\frac q{N^4}+\frac1N\right)^{1/8}.
\end{equation}
\end{cor}

\begin{proof}
Denote the sum by $S$ and put $u_x=f_x^{-1}\bmod q$.
By Cauchy--Schwarz,
\[
 |S|^2\le N\sum_x\left|\sum_y\beta_y\e_q(a u_xu_y)\right|^2.
\]
Write each squared absolute value as the ordinary square times
a factor $\gamma_x$ of modulus one. Expand and apply
Cauchy--Schwarz over the two $y$ variables. If $R(s)$ counts
ordered pairs with $u_y+u_{y'}=s$ modulo $q$, this gives
\[
 |S|^4\le N^4\sum_{s\bmod q}R(s)
             \left|\sum_x\gamma_x\e_q(a s u_x)\right|^2.
\]
Since $\sum R(s)^2=E$ and the sum over $s$ of the fourth powers
is at most $qE$ by orthogonality, $|S|^8\le N^8 q E^2$.
Substitution of \eqref{eq:energy} proves \eqref{eq:bil}.
\end{proof}

\par\Needspace{7\baselineskip}
\section{Replacing a modulus by a difference}\label{sec:exchange}

The reciprocal phase will come with a periodic function and a
second weight which depends on the modulus through one residue
class. The latter dependence is harmless on the diagonal if the
residue classes are kept together in the first Cauchy--Schwarz
inequality.

\begin{lem}\label{lem:exchange}
Let $H\ge 2$, $1\le H_1\le H$, $H^{2/3}\le P_1\le H$,
$H^{5/2}\le Q_*\le H^4$, and let $V$ be a positive integer.
Suppose $a_1,B,l$ are integers with $(a_1 l,Q_*)=1$.
For every $c\bmod V$ let $w_c$ be supported on a common
interval of length $O(H_1)$ and vanish unless $(B+lx,Q_*)=1$.
For each integer $p\sim P_1$ let $b_p(x)$ be periodic modulo $p$.
All the weights have modulus at most one. Then
\begin{align}
 &\left|\sum_{\substack{p\sim P_1\\(p,Q_*)=1}}\sum_x
         w_{p\bmod V}(x)b_p(x)
             \e_{Q_*}\left(\frac{a_1}{p(B+lx)}\right)\right|
 \notag\\
 &\hspace{12mm}\ll_\eps H^\eps P_1 H_1
    \left(\sqrt{\frac{P_1}{H_1}}
           +\sqrt V\left(\frac{H^3+Q_*}{P_1^4}\right)^{1/16}\right).
                                                    \label{eq:exchange}
\end{align}
The implied constant may depend on the interval length constant.
\end{lem}

\begin{proof}
Write $f(x)=B+lx$. If $P_1>H_1$ the first term suffices by
the trivial bound. Otherwise apply Cauchy--Schwarz over all
$(p,x\bmod p)$ at once. The square of the left hand side is
bounded by a constant times
\begin{equation}\label{eq:squares}
 P_1^2\sum_{\substack{p\sim P_1\\(p,Q_*)=1}}\sum_{r\bmod p}
   \left|\sum_{x\equiv r\bmod p}w_{p\bmod V}(x)
           \e_{Q_*}\left(\frac{a_1}{p f(x)}\right)\right|^2 .
\end{equation}
This includes all $p$ in the range, even if $b_p$ is identically
zero. Any enlargement is made while the squares are nonnegative.
Before the factor $P_1^2$, the diagonal costs $O(P_1 H_1)$ in
total. We fix $c=p\bmod V$ only for the off-diagonal terms.

For $x-y=pj\ne0$, $0<|j|\ll H_1/P_1$, we have
\begin{equation}\label{eq:difference}
      \frac{a_1}{p f(x)}-\frac{a_1}{p f(y)}
           =\frac{-a_1 l j}{f(x)f(y)}\pmod{Q_*}.
\end{equation}
This is the exchange of \cite[\S6]{Hu}. Given $j,x,y$ there
is only one possible $p$. Keep the common residue class of
$x,y\bmod |j|$ and write $x=x_0+|j|u$, $y=x_0+|j|v$.
The two new indices lie in a common interval of at most
$N=\lceil C H_1/|j|\rceil$ positions, with $C$ large enough
that $N\ge P_1$. Then $p=\operatorname{sgn}(j)(u-v)$.

We recall the cost of separating the remaining conditions.
An interval indicator on differences of indices from an interval
of $N$ positions is a sum of products of characters in the
two variables with total absolute coefficient $O(\log(2N))$.
Indeed, expand the relevant interval modulo $4N$ after
intersecting with $[-N,N]$. The normalized coefficients for
$|k|\le 2N$ are $O(1/(1+|k|))$ by the geometric series.
The condition $p\equiv c\bmod V$ has cost at most one by the
exact character expansion. The condition $(p,Q_*)=1$ costs
at most $\tau(Q_*)$ by inclusion-exclusion and the same expansion.
Here $\tau$ is the number of positive divisors.
Each resulting sum has two separate bounded weights on $u,v$.
In particular the restrictions on invertibility modulo $Q_*$
can stay in these weights.

Reduce \eqref{eq:difference} to modulus $q=Q_* /(Q_*,j)$ with
unit numerator. The step in the progression of denominators
is $l|j|$. We have
\[
  |j|\ll H^{1/3},\qquad q\gg H^{13/6},\qquad
  \frac{q}{(q,l^2j^2)}\gg H^{3/2}.
\]
Thus $100N\le q/(q,l^2 j^2)$ for large $H$, and bounded $H$
can be absorbed in the constant. Since $P_1\le H$,
\[
                 \frac q{N^4}+\frac1N
                    \le \frac{Q_*+H^3}{P_1^4}.
\]
Corollary~\ref{cor:bil} therefore bounds each separated sum by
\[
           H^{o(1)}N^2(Q_*,j)
                      \left(\frac{Q_*+H^3}{P_1^4}\right)^{1/8}.
\]
To sum over the common classes and differences, use
\[
 \sum_{0<|j|\ll H_1/P_1}|j|N^2(Q_*,j)
   \ll H_1^2\sum_{1\le j\ll H_1/P_1}\frac{(Q_*,j)}{j}
   \ll H^{o(1)} H_1^2.
\]
The last step follows on bounding the gcd by
$\sum_{d\mid Q_*,\,d\mid j}d$. There are at most $V$ choices
of $c$. Putting the two contributions back into \eqref{eq:squares}
and taking the square root proves \eqref{eq:exchange}.
\end{proof}

Keeping the progression in this argument lets us sum over $j$
at logarithmic and divisor-function cost. Separating the divisibility
condition $j\mid x-y$ directly and applying the bilinear estimate
on the entire interval would instead leave one sum of length
$H_1/P_1$ to pay for.

\par\Needspace{7\baselineskip}
\section{A short representative of each cubic root}\label{sec:norm}

We now turn to Theorem~\ref{th:exp}. The choice to be made
for each individual root must leave two independent weights
after differencing. In particular we need to see which part of
a norm can safely be divided out.

\subsection{The norm and the index form}

As in Section~\ref{sec:mass} take $a>0$, $f(T)=a^2F(T/a)$ and
$f(\xi)=0$. Write $\mathcal O=\Z[\xi]$ and always use the basis
$1,\xi,\xi^2$ of this order. For $m\sim M$ and $x\in\cR(m)$ choose
a nonzero triple $(t,u,v)$ with
\begin{equation}\label{eq:lattice}
       t-u(ax)-v(ax)^2\equiv0\pmod m,\qquad
                  |t|,|u|,|v|\le 2H .
\end{equation}
As in \cite[\S4.1]{EA}, two points of the integer cube $[0,\lfloor m^{1/3}\rfloor]^3$
have the same image modulo $m$, so such a choice is possible.
Make it once for each $(m,x)$. Put
\begin{equation}\label{eq:A}
      b_\xi=u\xi+v\xi^2,\qquad A(T)=\Nm_{\Q(\xi)/\Q}(T-b_\xi),
                      \qquad A(t)=gm .
\end{equation}
The map $\xi\mapsto ax$ defines a homomorphism
$\mathcal O\to\Z/m\Z$. Applying it to $A(b_\xi)=0$ proves
that $g$ is integral. Independence of the basis gives $A(t)\ne0$,
and $|A(t)|\ll_F H^3$ gives $0<|g|\ll_F1$. Conversely, at fixed
$(t,u,v,g)$ we know $m$ and there are at most $H^{o(1)}$ possible
$x$ by \eqref{eq:local}.

For large $H$ we have $(u,v)\ne(0,0)$. Thus $b_\xi$ generates
the cubic field, since there is no proper intermediate field.
Write
\[
  Q=Q(u,v)=\det[1,b_\xi,b_\xi^2],\qquad
              W(T)=W_0+W_1T+wT^2,
\]
where $W_0,W_1,w$ are the determinants obtained by replacing,
in turn, one column by $\xi$. Then
\begin{equation}\label{eq:cramer}
       W(b_\xi)=Q\xi,\qquad w=-v,\qquad
       W(t)\equiv aQx\pmod m.
\end{equation}
Here $Q\ne0$, $Q\ll_F H^3$ in absolute value, and
$|W(t)|\ll_F H^3$. If $\xi_1,\xi_2,\xi_3$ are the roots of $f$,
comparison of the two Vandermonde determinants gives
\begin{equation}\label{eq:form}
             Q(u,v)=\prod_{i<j}(u+(\xi_i+\xi_j)v).
\end{equation}
In particular $Q(U,1)$ is a fixed monic integral polynomial
with three distinct roots.

\subsection{The common factor in $u,v$}

Set $\ell=(u,v)>0$, $e=(\ell,m)$, $u'=u/\ell$, $v'=v/\ell$.
A prime on $Q,W,w,A$ denotes the construction with $u',v'$
in place of $u,v$. We have
\begin{equation}\label{eq:hom}
 Q=\ell^3 Q',\qquad W(T)=\ell^3 W'(T/\ell),\qquad
                A(T)=\ell^3 A'(T/\ell).
\end{equation}
The first two equalities follow directly from the column degrees
in the determinants. In particular $W(T)/\ell$ has integer coefficients.
Two divisibilities will be useful,
\begin{equation}\label{eq:div}
                  e^2\mid g,\qquad
             \frac{\ell m}{e}\mid aQz-W(t)
              \quad\text{for every }z\equiv x\pmod m.
\end{equation}
For the first, $e\mid t$ by \eqref{eq:lattice}. Dividing the
congruence by $e$ and applying the norm argument modulo $m/e$
gives $m/e\mid A(t)/e^3$. For the second, use
\eqref{eq:cramer} and divisibility by $\ell$, taking the least
common multiple. In particular $e$ is bounded even when $\ell$
is large. The division by $\ell/e$ will reduce the size of the
modulus on which we need to fix residue classes.

\subsection{A polynomial identity before division}

Write $f(X)=X^3+c_2X^2+c_1X+c_0$. To obtain the single pole
of Hu \cite[(3.4)]{Hu} we will need to divide an integer
congruence by $m$. The modulus that remains may share primes
with $m$. We therefore work first with an exact identity.
Put
\[
  J(T)=vT+u^2-c_2uv+c_1v^2,\qquad
  Z(T)=(u-c_2v)T-c_0v^2.
\]
We claim that
\begin{equation}\label{eq:pole}
                J(T)W(T)+v^2 A(T)=Q Z(T).
\end{equation}
Indeed, by expansion of the second Cramer determinant and
by taking the trace of $b_\xi$,
\[
 W_1=(u-c_2v)^2-c_1v^2,\qquad
 [T^2]A(T)=c_2u-(c_2^2-2c_1)v .
\]
Thus the left side in \eqref{eq:pole} has degree at most one.
The identity
\begin{equation}\label{eq:return}
 XJ(T)-Z(T)=(Xv-u+c_2v)(T-uX-vX^2)+v^2 f(X)
\end{equation}
gives $\xi J(b_\xi)=Z(b_\xi)$. By \eqref{eq:cramer} the two sides
of \eqref{eq:pole} agree at $b_\xi$, and this proves the claim
since $b_\xi$ has degree three.

Take $z\equiv x\bmod m$. By \eqref{eq:return} and
\eqref{eq:lattice} both numbers
\[
      R_z=\frac{azJ(t)-Z(t)}m,\qquad
      k=\frac{e(aQz-W(t))}{\ell m}
\]
are integers, using \eqref{eq:div} for $k$. Multiply the
definition of $k$ by $J(t)/\ell$ and use \eqref{eq:pole} to get
\begin{equation}\label{eq:exact}
      \frac{J(t)}{\ell}\,k-e(v')^2g=e\ell Q'R_z.
\end{equation}
Let $q\ge2$ divide $Q'$ with $(q,g)=1$.
Since $Q(u',0)=u'^3$ and $(u',v')=1$, the coefficient
$v'$ is a unit modulo $q$. Choose an integer $s_0$ with
\[
           s_0\equiv-((u')^2-c_2u'v'+c_1(v')^2)/v'\pmod q .
\]
Then $J(t)/\ell\equiv v'(t-\ell s_0)\bmod q$, so
\begin{equation}\label{eq:polemod}
               (t-\ell s_0)k\equiv e v'g\pmod q .
\end{equation}
The right side is a unit since $e^2\mid g$. In particular
$t-\ell s_0$ is invertible. This conclusion holds even when
$(q,m)>1$ or $(q,\ell)>1$.

For example, for $F(T)=T^3+2$, $m=125$ and $x=72$, take
$(t,u,v)=(1,-1,-3)$. Then $A(t)=125$, $g=e=\ell=1$,
$Q=-55$ and $W(t)=40$. With $q=55$ and $s_0=37$ the choice
$z=72$ gives $k=-32$ and
$(1-37)(-32)\equiv-3\bmod55$. This division would have
lost information modulo $5$ had we reduced modulo $55$
before dividing by $125$.

\par\Needspace{7\baselineskip}
\section{Separating the parts of the phase}\label{sec:phases}

We first give the decomposition without size restrictions. This
will specify the parameters that need to be controlled on average.
For a nonzero integer $D$ and $z>0$ integral, write
$[z]_D=\prod_{\pi\mid D}\pi^{v_\pi(z)}$, with $\pi$ running
over primes.

\subsection{Which factors to separate}

Fix $h$ as in Theorem~\ref{th:exp}. For each triple chosen in
\eqref{eq:lattice} and $d\sim P$ put
\begin{align}
 B_0&=6|agh|,\qquad
 Q_0=[|Q'|]_{B_0},\qquad q=|Q'|/Q_0,
       \qquad C=\frac{aQe}{\ell q},\label{eq:q}\\
 b&=[d]_{B_0 Qm},\quad d=bp,\quad V=|C|b,\quad
 V_1=[V]_q,\quad V_0=Cb/V_1,\quad Q_*=qV_1. \label{eq:b}
\end{align}
In particular $|C|=ae\ell^2 Q_0$. Here and below $p$ need
not be prime. We use \eqref{eq:pole} for $q\ge2$.
All the prime factors of $d$ which can also divide $m$ have
been put in $b$. We have
\[
  (p,B_0\ell Q'm)=1,\qquad
     (q,B_0)=1,\qquad (p,b)=1.
\]
We have also put the primes of the frequency $h$ into $B_0$.
This will make the numerator of the long phase a unit.
The three moduli $|V_0|,Q_*,p$ are pairwise coprime. The
part of $|C|b$ with prime factors in $q$ is included in $Q_*$.
It cannot simply be separated from $q$ by the Chinese remainder
theorem.

For $z\in\cR(md)$ with $z_m=x$, choose the reduction
$z_1=z\bmod mb$ and put $\theta=z\bmod p$. The definition
of $k$ gives
\begin{equation}\label{eq:real}
                 \frac z{md}=\frac{W(t)}{aQmd}+\frac{k}{Cqbp}.
\end{equation}
Use any fixed representatives, and define $k_0$ by the same
formula with $z_1$ in place of $z$. Then $k\equiv k_0\bmod Cqb$.
We allow signed nonzero moduli in the characters, with inversion
taken modulo the absolute value. A character of modulus $1$ or
$-1$ is identically one.

\subsection{Lifting the pole to $Q_*$}

By \eqref{eq:polemod} we have $k_0\equiv e v'g/(t-\ell s_0)\bmod q$.
The denominator is also a unit modulo $Q_*$, which has the same
prime divisors as $q$. Thus for a unique residue $z_t\bmod V_1$,
given the representatives and $z_1$, we have
\begin{equation}\label{eq:lift}
       k_0\equiv \frac{ev'g}{t-\ell s_0}+q z_t\pmod{Q_*}.
\end{equation}
This only uses the identity modulo $q$. No identity for the
index form modulo $Q_*$ is being assumed.

Split the second phase in \eqref{eq:real} by the Chinese
remainder theorem. By \eqref{eq:lift} its factor modulo $Q_*$
gives a long phase
\begin{equation}\label{eq:long}
           \e_{Q_*}\left(\frac{h e v'g}
                                {V_0 p(t-\ell s_0)}\right)
\end{equation}
and the first of the following two small factors,
\begin{equation}\label{eq:small}
       \e_{V_1}\left(\frac{h z_t}{V_0 p}\right)
              \e_{V_0}\left(\frac{h k_0}{Q_*p}\right).
\end{equation}
Their dependence on $p$ is through $p\bmod V$,
since $V=|V_0|V_1$. Finally $k\equiv e g(aQ\theta-W(t))/(\ell A(t))$
modulo $p$. Hence the remaining factor is
\begin{equation}\label{eq:periodic}
      \e_p\left(\frac{h e g(aQ\theta-W(t))}
                       {\ell A(t) C q b}\right).
\end{equation}
At fixed $u,v,g,e,Q_0,b$ this is periodic in $t$ modulo $p$
for fixed $p,\theta$. Give it value zero where $(p,A(t))>1$,
which enforces $(p,m)=1$ when $(p,B_0)=1$.

\subsect{An example where $q$ and $b$ overlap}
Take $F(T)=T^3+2$, $m=23$, $x=7$ and $(t,u,v)=(1,1,-2)$.
Here $1-7+2\cdot7^2=92$, $A(t)=23$, $g=e=\ell=1$,
$Q=-15$ and $W(T)=-16+T+2T^2$.
For $d=55$, $z=697$ and $h=1$ one has
\[
 b=V_1=q=5,\quad C=-3,\quad p=11,\quad
 z_1=7,\quad \theta=4,\quad k=-454,\quad k_0=-4.
\]
Indeed $23\cdot55$ divides $697^3+2$. Taking $s_0=3$
gives $z_t=4\bmod5$. The real term, the two small factors
together, the long phase and the periodic factor give respectively
\[
       \frac{697}{23\cdot55}\equiv
       \frac{13}{18975}+\frac1{15}+\frac3{25}+\frac4{11}
                         \pmod 1 .
\]
The denominator $25$ explains the lift in \eqref{eq:lift}.
The example illustrates an algebraic identity and does not
require the size conditions imposed in the next section.

\subsection{Separation of the real phase}

We record an elementary estimate for products of real variables.
A function of two variables has separation cost at most $D$
on a given range if it is a sum or integral of products of
functions of modulus at most one, one in each variable, with
total absolute coefficient or total variation at most $D$.
A uniform bound for bilinear forms with separate weights then
applies at a loss of at most $D$.

\begin{lem}\label{lem:real}
For $R\ge1$, the function $\e(xy)$ on $|x|\le R$, $1/2\le y\le1$
has separation cost $O(\sqrt R)$. For any fixed smooth function
$\Phi$ with compact support, the function
$\widehat\Phi(\lambda xy)$ on $1/2\le x,y\le1$ has separation
cost $O_{A,\Phi}((1+|\lambda|)^{-A})$ for each fixed $A>0$.
Here $\widehat\Phi(\xi)=\int_\R\Phi(u)\e(-\xi u)\dd u$.
\end{lem}

\begin{proof}
For $|x|\le1$ use the Taylor series. On a dyadic range
$D<|x|\le2D$, $D\ge1$, fix the sign and use
$u=\log(|x|/D)+\log y$. Multiply $\e(\pm D\exp u)$ by a
fixed smooth function of compact support identically one on
$[-\log2,\log2]$, and take a Fourier series on a fixed larger
interval. The Fourier coefficients $c_k$ satisfy
\[
 \sum_k|c_k|^2\ll1,\qquad \sum_k k^2 |c_k|^2\ll D^2
\]
by Parseval and differentiation. Cauchy--Schwarz on
$|k|\le D$ and then with weights $|k|$ on the complement
give $\sum_k|c_k|\ll\sqrt D$. Each character separates in
$x,y$, and the dyadic costs form a geometric sum.
For the second assertion use $u=\log x+\log y$ and a cutoff
equal to one on $[-2\log2,0]$. All fixed derivatives of
$\widehat\Phi(\lambda\exp u)$ decay to arbitrary order uniformly
on the support by integration by parts. The same Fourier argument
gives the claimed cost.
\end{proof}

\par\Needspace{7\baselineskip}
\section{Summing over the cubic representatives}\label{sec:sum}

We prove Theorem~\ref{th:exp}. Throughout, the number of positive
integers $n\le H^{O(1)}$ supported on the prime divisors of
a nonzero integer $D$ of size $H^{O(1)}$ is $H^{o(1)}$, uniformly
in $D$. Indeed, for any fixed $\eta>0$ the count up to $H^A$
is at most
\[
             H^{A\eta}\prod_{\pi\mid D}(1-\pi^{-\eta})^{-1}.
\]
The product is $H^{o(1)}$ for fixed $\eta$, by
$2^{\omega(|D|)}\le\tau(|D|)=H^{o(1)}$. This estimate applies in
particular when $D$ contains the frequency $h$.

\subsection{The distribution of the index form}

Put $U=H/\ell$. For $w_0\ge1$ and $R\ge1$, the number of
primitive pairs $u',v'$ with $|u'|,|v'|\le2U$ satisfying
\[
              w_0\mid Q',\qquad 0<|Q'|\ll_F U^3/R
\]
is
\begin{equation}\label{eq:area}
              \ll H^{o(1)}\left(\frac{U^2}{w_0R^{2/3}}+U\right)
                    \qquad (U\ge1).
\end{equation}
We need only $w_0\ll_F H^3$ since $Q'\ne0$.
For $v'\ne0$, two of the three factors in \eqref{eq:form}
have absolute value $\gg_F|v'|$ because the three slopes
are distinct. At least one factor has absolute value
$\ll_F UR^{-1/3}$. Thus for fixed $v'$ the admissible $u'$ lie
in at most three intervals of lengths
\[
        O_F\left(\min\left(UR^{-1/3},\frac{U^3}{R|v'|^2}\right)\right).
\]
Also $(v',w_0)=1$. By the argument of \eqref{eq:local}
applied to the separable polynomial $Q(T,1)$, there are at most
$H^{o(1)}$ possible classes of $u'$ modulo $w_0$. Sum the
lengths by splitting at $|v'|=UR^{-1/3}$ and include the
rounding cost. The case $v'=0$ has $|u'|=1$.
This proves \eqref{eq:area}. The saving $R^{-2/3}$ will
pay for the real phase of \eqref{eq:real} even at $|h|=MP$.

\subsection{Removing a small exceptional set}

Let $\delta=1/16$. We may impose
\begin{equation}\label{eq:cuts}
 \ell\le H^\delta,\qquad |Q|\ge H^{3-2\delta},\qquad
                   Q_0\le H^\delta,\qquad b\le H^\delta.
\end{equation}
The total cost is $O(KH^{-\delta+o(1)})$.
To see that this suffices, note that $\cB\ge H^{-1/24}$
by comparing $P$ with $H^{11/12}$. For the counts below we
may use \eqref{eq:local} and the bounded number of possible $g$
to pay $H^{o(1)}$ per triple and per $d$, including all choices
of roots.

The number of pairs with $\ell>H^\delta$ is
$\ll\sum_{H^\delta<\ell\le2H}(H/\ell)^2\ll H^{2-\delta}$.
For smaller $\ell$ the second exclusion costs
$\ll H^{2-4\delta/3+o(1)}$ pairs by \eqref{eq:area} with
$w_0=1$, $R=H^{2\delta}$, summed over $\ell$.
There are $O(H)$ choices of $t$ per pair.
For fixed $m,x$ the possible $b$ in \eqref{eq:b} have prime
divisors in $B_0 Qm$, so their number is $H^{o(1)}$.
Those exceeding $H^\delta$ account for at most
$P H^{-\delta+o(1)}$ choices of $d$.

For the third exclusion fix $\ell,g$. Since every prime
dividing $Q_0$ divides $B_0$, there are only $H^{o(1)}$ possible
values $w_0=Q_0$. For each $w_0>H^\delta$ use
\eqref{eq:area} with $R=1$ and then the $O(H)$ choices of $t$.
The number of excluded triples here is at most
\[
  H^{1+o(1)}\sum_{\ell\le H^\delta}
      \left(\frac{(H/\ell)^2}{H^\delta}+\frac H\ell\right)
          \ll H^{3-\delta+o(1)}.
\]
This completes the proof of the exclusions.

\subsection{The sum for fixed parameters}

Fix $u,v,g,e,b$. The quantities in \eqref{eq:q} are then
fixed. The prime factors of $b$ outside $B_0 Q$ come from $m$.
Thus
\begin{equation}\label{eq:rad}
          l=\prod_{\substack{\pi\mid b\\\pi\nmid B_0 Q}}\pi
                  \ \mid\ m,\qquad (l,Q_*p)=1 .
\end{equation}
By \eqref{eq:cuts} and the definition of $V_1$,
\[
   q\ge H^{3-6\delta},\qquad Q_*=qV_1\le q|C| b\ll_F H^3 b,
   \qquad l\le H^\delta .
\]
The following separation of the indices will allow the use
of Lemma~\ref{lem:exchange}.

\begin{enumerate}
\item Choose one of at most $3^{\omega(l)}$ classes $t_0\bmod l$
with $A(t_0)\equiv0\bmod l$, and write $t=t_0+lj$. The
class count follows from monicity of $A$ and squarefreeness of
$l$.
Fix a root $\theta_b\bmod b$. For any $t$ we know $m=A(t)/g$.
List all pairs $(x,z_1)$ with $x\in\cR(m)$ assigned the triple
$(t,u,v)$ and $z_1\in\cR(mb)$ reducing to $x,\theta_b$.
Require the prescribed $e$ and that every prime of $b$
divide $B_0 Qm$. All these restrictions are on $t$.
The number of possible pairs per $t$ is at most $H^{o(1)}$.
Order each list in any fixed way and sum separately over
the position in the list, using zero at missing positions.
This includes the case where the two reductions do not
determine a unique lift to $mb$.

\item The remaining indices are $p\sim P_1=P/b$ with
$(p,B_0 Q b)=1$ and roots $\theta\bmod p$. Set the periodic
weight to zero for all other $p$. The condition $(p,m)=1$
is enforced in \eqref{eq:periodic}. These conditions
give exactly the prescribed splitting of $d=bp$ in \eqref{eq:b}.
For every allowed pair $z_1,\theta$ the Chinese remainder theorem
gives a unique root modulo $md$, and its reduction modulo $d$
depends only on $\theta_b,\theta$ and $b,p$. Thus the second
coefficient can be included in the sum of \eqref{eq:periodic}
over $\theta$, giving a function periodic modulo $p$ in $j$
of modulus $O(H^{o(1)})$. The first coefficient belongs to the
weight of $j$, together with \eqref{eq:small} for a specified
class of $p\bmod V$. For classes $c$ with $(c,V)>1$ set
$w_c=0$ in Lemma~\ref{lem:exchange}. Thus no inverse in
\eqref{eq:small} is needed on those classes.
\end{enumerate}

It remains to separate the real term in \eqref{eq:real}.
Write $R=\max(1,H^3/|Q|)$. Its phase is $\e(X_t P/d)$,
where $X_t=h W(t)/(aQmP)$ and $|X_t|\ll_F R$ because
$|h|\le MP$. Lemma~\ref{lem:real} gives separate weights
at cost $O_F(\sqrt R)$. For the phase \eqref{eq:long} take
\[
    B=t_0-\ell s_0,\qquad
    a_1\equiv h e v'g/V_0\pmod{Q_*}.
\]
We have $(a_1l,Q_*)=1$ since $Q_*$ and $q$ have the same prime
divisors and $q$ is coprime to $B_0 V_0 v'$. The $j$ interval
has length $O(H_1)$ for $H_1=H/l$, and $P_1\ge H^{3/4-\delta}$.
All the hypotheses of Lemma~\ref{lem:exchange} hold for large $H$.

Summing over the choices of class, root $\theta_b$ and list
position, the bound for fixed $u,v,g,e,b$ is therefore
\begin{equation}\label{eq:bill}
 H^{o(1)} PH\sqrt R
 \left(
      \frac1{b^{3/2}\sqrt l}\sqrt{\frac P H}
    + \frac{\ell\sqrt{Q_0}}{l b^{3/16}}
                       \left(\frac{H^3}{P^4}\right)^{1/16}
 \right).
\end{equation}
Indeed, $V=ae\ell^2 Q_0 b$ and $e$ is bounded.
After factoring out $PH$, the off-diagonal dependence on $b$
is at most $b^{-1}b^{1/2}b^{1/4}b^{1/16}=b^{-3/16}$.
This bound includes the extra prime powers in the lift
\eqref{eq:lift}.

\subsection{The two divisor sums}

For the first term of \eqref{eq:bill}, simply sum $b^{-3/2}$.
For the second, write $b=b' b''$ with $b'=[b]_{B_0 Q}$.
There are $H^{o(1)}$ choices of $b'$ and $l=\rad(b'')$.
The sum
\[
              \sum_{n\ge1}\frac{1}{n^{3/16}\rad(n)}
\]
converges by its Euler product. Thus only $\ell\sqrt{Q_0}$
remains in that term.

Divide $R$ into dyadic ranges $R_0\le R<2R_0$, $R_0\ge1$.
On \eqref{eq:cuts}, for $w_0\le H^\delta$ and $R_0\le H^{2\delta}$
we have $w_0 R_0^{2/3}\le U$. Hence \eqref{eq:area} is at most
$H^{o(1)} U^2/(w_0 R_0^{2/3})$. With $w_0=1$ this suffices for
the first term since $\sum_{R_0}R_0^{-1/6}\ll1$ on dyadic ranges.
For the second, fix $\ell,g$ before summing over $w_0=Q_0$.
After the pair count the additional sum is bounded by
\[
      \sum_{\substack{w_0\le H^\delta\\{}[w_0]_{B_0}=w_0}}
                            \frac1{\sqrt{w_0}}\ll H^{o(1)}
\]
by the support condition on the prime divisors.
Finally $\sum_{\ell\le H^\delta}\ell(H/\ell)^2\ll H^2\log H$.
We obtain $H^{o(1)}PH^3\cB$ as claimed in \eqref{eq:exp}. \qed

\par\Needspace{7\baselineskip}
\section{Returning to the interval of integers}\label{sec:intervals}

We finish by deducing Theorem~\ref{th:count} from
Theorem~\ref{th:exp}. The choice of intervals inside the
sum in \eqref{eq:count} requires the separation of a moving
endpoint. We spell this out because the densities used in
Section~\ref{sec:mass} require an error smaller than $X$
even when $K>X$.

Choose an interval $I=(A,B]$, an interval $J$ and a complex
factor of modulus at most one separately for each $(m,x)$.
A uniform bound for the resulting linear combination of
$\Delta(m,x;I,J)$ suffices, since we can choose a phase for each
of the finitely many rows and then take suprema. Separate
$d\in J$ at cost $O(\log(2P))$ by the interval expansion in
Section~\ref{sec:exchange}. Its coefficients depend on the
row, with bounds $O(1/(1+|k|))$ independent of the row.

Put
\[
           \eta=\min\{1,(K\cB/X)^{2/3}\},\qquad D=\eta X .
\]
Then $H\le D\le X$, since $X\ge H$ and $K\cB\ge H$.
Take a nonnegative smooth function $\Phi$ supported on $[-1,1]$
of integral one. Write $\Phi_D(u)=D^{-1}\Phi(u/D)$.
First replace the indicator of $(A,B]$ by
$\mathbf 1_{(A,B]}*\Phi_D$. We allow endpoints of absolute
value at most $4X$ in this calculation.
By Poisson summation in the class $z\bmod md$,
the zero frequency is $(B-A)/(md)$. For $h\ne0$ the term is
\begin{equation}\label{eq:poisson}
    \frac{\e(-h A/(md))-\e(-h B/(md))}{2\pi i h}
           \widehat\Phi\left(\frac{hD}{md}\right)\e_{md}(hz).
\end{equation}
For $1\le|h|\le K$, the endpoint factor for $A$ separates
by Lemma~\ref{lem:real} with $x=-hA/(mP)$ and $y=P/d$.
The cost is $O((1+|h|X/K)^{1/2})$, and likewise for $B$.
The transform separates with $x=M/m$, $y=P/d$ at cost
$O_N((1+|h|D/K)^{-N})$ for each fixed $N$.
Theorem~\ref{th:exp} therefore bounds the total at these
frequencies by
\[
 H^{o(1)}K\cB\sum_{1\le h\le K}
     \frac{(1+hX/K)^{1/2}}{h(1+hD/K)^2}
       \ll H^{o(1)}K\cB\,\eta^{-1/2}.
\]
Here $1+hX/K\le\eta^{-1}(1+hD/K)$. For $|h|>K$ use
\eqref{eq:local} and rapid decay directly in \eqref{eq:poisson}.
The bound $O_N(H^{o(1)}KD^{-N})$ is negligible.

The difference from the sharp count is supported within distance
$D$ of the endpoints. Each such interval is majorized by the
convolution of $\Phi_D$ with the indicator of the interval of
radius $2D$ about the same endpoint. Drop all weights and the
restriction to $J$ in this positive error. The preceding calculation
still applies. Its zero frequencies now cost $H^{o(1)}D$ and
the others cost $H^{o(1)}K\cB\,\eta^{-1/2}$.
This proves the bound
\[
          H^{o(1)}\big(\eta X+K\cB\,\eta^{-1/2}\big),
\]
which gives \eqref{eq:count}. When the intervals depend on
$(d,z_d)$ instead, use $x=-hA/(dM)$ and $y=M/m$ for the
endpoint and expand the moving interval in $m$. The exponential
sum itself is unchanged. \qed

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, drafting, literature search
and internal reviews. No part is claimed to have been verified
and understood by a human. The accompanying Python program
\texttt{cubics\_checks.py} tests finite instances of the phase
identities, including a comparison of the two enumerations of
roots with multiplicities. It also checks the pairs after
differencing, reciprocal congruences and logarithmic weights.
The file \texttt{Cubics.lean} uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It checks selected algebraic and finite steps, including
\eqref{eq:polemod} with shared factors (\texttt{shared\_pole}),
the combined charge after enlarging the positive sums to
rectangles (\texttt{coverage}), and the numerical inequalities
at the end of Section~\ref{sec:mass}. Neither file formalizes
the estimates for sums of roots or the asymptotic conclusion.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}